\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\newcommand\C{\mathbb C}

\newcommand\Z{\mathbb Z}

\newcommand\T{\mathbb T}

\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\diag}{diag}

\theoremstyle{definition}

\allowdisplaybreaks
\title[Singular values of multivariate Fourier matrices]{Singular values of clustered multivariate Fourier matrices\\ and uniform sampling of sparse exponential sums}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{1 January 2027}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Singular values of clustered multivariate Fourier matrices and uniform sampling of sparse exponential sums},
 pdfkeywords={Nonuniform Fourier matrix, Vandermonde matrix, sparse Fourier transform, subspace embedding, leverage score, super-resolution, Hecke coefficients},urlcolor=blue}
\begin{document}
\begin{abstract}
For $n$ arbitrary nodes on the $d$-torus and a rectangular grid with side lengths at least $n$, we compare the normalized Fourier Gram matrix in both directions with a block matrix of polynomial kernels. Its blocks have degree at most $n-1$, and the comparison constants depend only on $n,d$. The estimate controls all singular values through nested collisions and degenerating configurations. On a grid of size $N$, one random sample of $O_d(\epsilon^{-2} n^2\log^d(2n)\log(2N))$ weighted rows preserves squared norms within relative error $\epsilon$ simultaneously for every choice of nodes and amplitudes with high probability. For fixed $n,d,\epsilon$ the logarithmic dependence on $N$ is optimal. In one dimension a quadratic-time ordering by truncated gaps estimates every singular value up to constants depending only on $n$.
\end{abstract}
\maketitle

\section{A polynomial kernel for arbitrary Fourier nodes}
Fourier nodes may approach one another at several rates and simultaneously approach a lower-dimensional variety. One can retain all of this geometry in a polynomial kernel of degree at most one less than the number of nodes. The kernel compares quadratic forms, so it controls the noise amplification of any prescribed linear combination. A second result allows the sampling grid to be compressed before the nodes are known.

Let $n\ge2$, $L_\ell\ge n$, $I=\prod_{\ell=1}^d\{0,\ldots,L_\ell-1\}$ and $N=|I|$. For $z_1,\ldots,z_n\in\T^d$, $\T=\{z\in\C:|z|=1\}$, write
\[
 V_{mj}=\prod_{\ell=1}^d z_{j\ell}^{m_\ell},\qquad m\in I .
\]
For each coordinate $\ell$, join indices $i,j$ when $L_\ell|z_{i\ell}-z_{j\ell}|\le1$ and take connected components. Intersect the $d$ resulting partitions to form cells $C$. For each coordinate component choose one of its coordinate values as center. Write $\zeta_{C\ell}$ for the corresponding center on $C$ and $u_{j\ell}=L_\ell(z_{j\ell}-\zeta_{C\ell})$ for $j\in C$. Thus $|u_{j\ell}|\le n-1$. Define the block diagonal matrix $K$ by
\[
 K_{ij}=\left(1+\sum_{\ell=1}^d\overline{u_{i\ell}}u_{j\ell}\right)^{|C|-1}
 \quad(i,j\in C).
\]

\begin{thm}\label{multigram}
For arbitrary nodes, including repetitions, in positive semidefinite order,
\[
 c_{n,d}K\ \le\ N^{-1}V^*V\ \le\ C_{n,d}K
\]
with positive constants independent of the side lengths and configuration. In particular $\sigma_j(V)\asymp_{n,d}\sqrt{N\lambda_j(K)}$ in decreasing order. The matrix can be formed in $O(n^2(d+\log n))$ arithmetic operations by repeated squaring.
\end{thm}

For distinct nodes, each block is invertible by polynomial interpolation. For a point $u_i$ one may multiply one affine factor for each other point of the block, vanishing there and nonzero at $u_i$. Thus the squared least-squares amplification for estimating $b^*a$ from $Va$ is comparable to $N^{-1}b^*K^{-1}b$ for every vector $b$, by inversion. The block formula works on highly anisotropic grids. Diab and Batenkov \cite{DB26} prove near orthogonality for separated clusters on cubic grids and derive spectral scaling from local geometry. Here the comparison constants need not be close to one. In return a single finite quadratic-form comparison covers every configuration at every admissible grid size.

\begin{thm}[Simultaneous row sampling]\label{rows}
Let $0<\epsilon,\delta<1/2$, $b_\ell(m)=\min(m_\ell+1,L_\ell-m_\ell)$, and draw $M$ rows independently with probabilities
\[
 p_m\ \propto\ \prod_{\ell=1}^d\frac1{\max\{b_\ell(m),L_\ell/n^{2d}\}}.
\]
For
\[
 M\ge C_d\epsilon^{-2} n\log^d(2n)\left(n\log(2N)+\log(2/\delta)\right)
\]
one has with probability at least $1-\delta$, simultaneously for every $z_1,\ldots,z_n\in\T^d$ and every $a\in\C^n$,
\[
 (1-\epsilon)\|Va\|_2^2\le\frac1M\sum_{j=1}^M
 \frac{|(Va)_{m(j)}|^2}{p_{m(j)}}\le(1+\epsilon)\|Va\|_2^2.
\]
Every linear map satisfying these inequalities requires $\gg\log N$ complex output coordinates.
\end{thm}

The routines \texttt{fourier\_kernel} and \texttt{sample\_fourier\_rows} evaluate the comparison matrix and draw weighted rows. The distribution depends only on the side lengths, dimension and sparsity. Applying the theorem with $2n$ controls all pairwise distances between sums of at most $n$ frequencies, provided the side lengths are at least $2n$. The one-dimensional leverage approach of Eldar, Li, Musco and Musco \cite[Appendix~C]{ELMM} arose in low-rank Toeplitz covariance estimation. We use a box estimate involving the rank only once in the interior, then cover all signals, including limits of nearly cancelling sums. This gives a simultaneous guarantee for data-dependent nodes.

\section{Singular values from the node gaps}
How many singular values become small when several Fourier nodes approach one another at different rates? Let $V=(z_j^m)_{0\le m<L,\ 1\le j\le n}$, where the $z_j$ are distinct points of the unit circle and $L\ge n$. Form an ordering $j_1,\dots,j_n$ by taking any first node, then maximizing at each step the product
\[
 g_s=\prod_{r<s}\min\{1,L|z_{j_s}-z_{j_r}|\}.
\]
Corollary~\ref{greedy} gives $\sigma_s(V)\asymp_n\sqrt L\,g_s$ in decreasing singular value order. The computation takes $O(n^2)$ operations, independently of $L$. Theorem~\ref{spectrum} gives an equivalent formula symmetric in the nodes and a bound for each row of the pseudoinverse.

Batenkov, Diederichs, Goldman and Yomdin \cite[Theorems~2.2 and 2.3]{BDGY} compare a separated collection of clusters with its individual blocks and give power laws for approximately uniform clusters. Kunis and Nagel \cite{KN} use products of inverse local gaps to control the smallest singular value. Li \cite{Li} gives explicit multiscale lower bounds for that value for unrestricted node sets with $L\ge6n$. The ordering above treats the full spectrum for every $L\ge n$, including the square case. It uses no prescribed partition into clusters. Its comparison constants depend on the total number of columns.

\subsection*{A window estimate for the coefficients of an Euler factor}
The proof uses a two-sided estimate for linear recurrences with unit-modulus roots. We begin with the case of a reciprocal polynomial, where the formula involves only the node gaps.
Write $\T=\{z\in\C:|z|=1\}$. For $z_1,\ldots,z_n\in\T$ define
\[
 \prod_{j=1}^n(1-z_jt)^{-1}=\sum_{m\ge0}h_m t^m,\qquad
 W_L=\max_j\prod_{k\ne j}(|z_j-z_k|+L^{-1})^{-1}.
\]
A window has the form $I=[a,a+L)\cap\Z$, with integers $a\ge0$ and $L\ge n$.
Write $M_q(x;I)=(L^{-1}\sum_{m\in I}|x_m|^q)^{1/q}$, with the maximum for $q=\infty$.

\begin{thm}\label{main}
For every $a$ one has $M_1(h;I)\gg_n W_L$. If $a\le BL$, then for every $0<q\le\infty$
\begin{equation}\label{scale}
 M_q(h;I)\asymp_{n,B,q} W_L.
\end{equation}
At least $c_{n,B}L$ indices in such a window satisfy $|h_m|\ge c_{n,B} W_L$ for some $c_{n,B}>0$.
\end{thm}

At any unramified finite place of a unitary cuspidal representation of $\GL_n$ over a number field, take $z_j$ to be the Satake parameters in unitary normalization. Theorem~1.2 of \cite{VII} puts them on $\T$. Then $h_m$ is the standard Dirichlet coefficient at the $m$th power of the prime ideal. The usual bound $\binom{m+n-1}{n-1}$ corresponds to complete coincidence. Formula~\eqref{scale} gives the actual block size even when different gaps cross the scale $1/L$ at different rates. For instance a pair at distance $\delta$, separated from all other points which are themselves uniformly separated, contributes order $\min(L,\delta^{-1})$.

The same problem for a linear combination of powers needs the numerator as well. A local estimate for an exponential polynomial usually compares its size on two sets, as in the Tur\'an--Nazarov theory \cite{N}. Here the comparison is between a discrete window and algebraic data of bounded size. In particular the formula distinguishes cancellation in the numerator from collision in the denominator.

\section{The resolvent on small disks}
Put $Q(w)=\prod_j(w-z_j)$ and let $Sx_m=x_{m+1}$.
For a sequence satisfying $Q(S)x=0$ on the nonnegative integers, define the polynomial $A_a$ of degree less than $n$ by
\[
 \frac{A_a(w)}{Q(w)}=\sum_{m\ge0}x_{a+m}w^{-m-1}.
\]
The relation follows formally by multiplication. Only the first $n$ entries of the window are required. Equivalently, $A_a$ is the remainder of $w^a A_0$ modulo $Q$, since $A_{a+1}=w A_a-x_a Q$. Define
\[
 D_j=\prod_{k\ne j}(|z_j-z_k|+1/L),\qquad
 H_a=\max_j D_j^{-1}\max_{|w-z_j|\le1/L}|A_a(w)|.
\]

\begin{thm}\label{general}
For every such recurrence and every window,
\[
  M_\infty(x;I)\le e n 3^{n-1}H_a,\qquad
  H_a\le C_n M_1(x;I).
\]
Consequently $M_q(x;I)\asymp_{n,q} H_a$ for all $0<q\le\infty$. The disk maximum can be replaced up to a factor $n$ by
$\max_{0\le r<n}|A_a^{(r)}(z_j)|/(r!L^r)$.
\end{thm}
\begin{proof}
Cauchy's formula at infinity gives $x_{a+m}$ as the integral of $w^m A_a(w)/Q(w)$ divided by $2\pi i$ around the union of the disks. Its oriented boundary consists of circular arcs, including any inner boundaries. On the portion belonging to circle $j$ every distance $|w-z_k|$ is at least $1/L$ and at least $|z_j-z_k|-1/L$. Thus $|Q(w)|\ge 3^{1-n} D_j/L$. The length is at most $2\pi n/L$ and $|w|^m\le e$ for $m<L$. Coincident circles are used once and tangencies do not affect the integral.

For the reverse bound translate $a$ to zero. Order the roots so that the disk under consideration is the last one, and abbreviate $D=D_n$. With
\[
 P_w(X)=\frac{Q(X)-Q(w)}{X-w}
       =\sum_{i=1}^n\prod_{k<i}(X-z_k)\prod_{k>i}(w-z_k)
\]
we have $A_m(w)=(P_w(S)x)_m$ by comparing coefficients at infinity. For $n\ge2$, $|w-z_n|\le1/L$ implies $|w|^{-m}\le4$ for $m\le L$. Hence
\begin{equation}\label{transport}
 A_0(w)=w^{-m}(P_w(S)x)_m+Q(w)\sum_{b<m}w^{-1-b}x_b .
\end{equation}
The second term costs at most $4D M_1$, because $|Q(w)|\le D/L$.

Take a nonnegative mass $\eta$ of sum one supported in $[0,L-n]$, satisfying
$\|\Delta^r\eta\|_\infty\le C_n L^{-1-r}$ for $0\le r<n$, where $\Delta f(m)=f(m-1)-f(m)$ on $\Z$. For example convolve $n$ copies of the uniform mass on $[0,\lfloor L/n\rfloor-1]$. Each difference can fall on a separate copy, costing $2/\lfloor L/n\rfloor$ in $\ell^1$, while one undifferenced copy supplies the supremum bound.

Average \eqref{transport} against $\eta_m$. Moving $S-z_k$ to the weight $w^{-m}\eta_m$ gives $w^{-m}((w-z_k)+w\Delta)\eta_m$. Thus the $i$th term after summation by parts is bounded in absolute value by
\[
 C_n M_1 \prod_{k\ne i}(|w-z_k|+1/L)\le C'_n M_1 D.
\]
Indeed the missing factor $|z_n-z_i|+1/L$ is at least $1/L$, the size of the factor contributed by $k=n$ if $i\ne n$. All translated weights lie inside the window. This proves the lower estimate. Rank one follows directly.

The comparison of the maximum and mean forces a positive proportion above half the lower bound for the mean, giving all $q$. Cauchy's estimate and Taylor expansion give the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Here $A_0=w^{n-1}$, so $|A_a(z_j)|=1$ for every $a,j$. Apply Theorem~\ref{general} for the lower bound. For the upper bound integrate $w^{m+n-1}/Q(w)$ on the same arcs for $m\in I$. Its numerator is bounded by $e^{B+2}$. The positive proportion follows as above.
\end{proof}

\section{The full singular spectrum of a Fourier matrix}
For distinct points $z_1,\ldots,z_n$ consider the $L$ by $n$ matrix $V=(z_j^m)_{0\le m<L}$. Set $F_0=1$ and
\[
 F_s=\max_{|J|=s}\prod_{\substack{i<j\\i,j\in J}}
                \min(1,L|z_i-z_j|)\qquad (1\le s\le n).
\]
\begin{thm}\label{spectrum}
For the singular values in decreasing order and the Moore--Penrose inverse,
\[
 \sigma_s(V)\asymp_n\sqrt L\, F_s/F_{s-1},\qquad
 \|(V^\dagger)_{j,\cdot}\|_2\asymp_n
 L^{-1/2}\prod_{k\ne j}\max\{1,(L|z_j-z_k|)^{-1}\}.
\]
\end{thm}

For a single cluster with all gaps comparable to $\delta\le1/L$, the ratios $F_s/F_{s-1}$ have order $(L\delta)^{s-1}$, recovering the single-scale behavior in \cite{BDGY}. The ratios also distinguish unequal gaps within the same cluster.

\begin{proof}
For $x=Vb$, $A_0(z_j)=b_j Q'(z_j)$ by partial fractions. Theorem~\ref{general} therefore gives the asserted upper bound for the norm of the functional $x\mapsto b_j$ on the range, which equals the row norm since $V^\dagger$ vanishes on the orthogonal complement. For the lower bound let $J=\{k:|z_k-z_j|\le1/L\}$, $c=|J|$. Take $x$ whose resolvent is $1/\prod_{k\in J}(w-z_k)$. Its entries have modulus $O_n(L^{c-1})$ by expansion at infinity. The residue $b_j$ is $\prod_{k\in J\setminus\{j\}}(z_j-z_k)^{-1}$, proving the reverse estimate.

The distance of column $j$ to the span of the other columns is the reciprocal row norm. Apply this fact to successive submatrices on the columns of an arbitrary subset $J$. Gram--Schmidt gives
\[
 \det(V_J^*V_J)^{1/2}\asymp_n L^{|J|/2}
 \prod_{i<j,\ i,j\in J}\min(1,L|z_i-z_j|).
\]
Summing the squared expressions for all subsets of cardinality $s$ gives the $s$th elementary symmetric polynomial of the squared singular values. Both sides are comparable to their largest term since the number of terms depends only on $n$. Thus $\prod_{j\le s}\sigma_j\asymp_n L^{s/2}F_s$. Division finishes the proof.
\end{proof}

\begin{cor}[Quadratic-time ordering]\label{greedy}
Start with $J_0=\varnothing$. Choose $j_s$ outside $J_{s-1}$ maximizing
\[
 g_s=\prod_{k\in J_{s-1}}\min(1,L|z_{j_s}-z_k|)
\]
and add it to get $J_s$. Then $\sigma_s(V)\asymp_n \sqrt L\, g_s$ for every $s$. The costs are $O(n^2)$ arithmetic operations and $O(n)$ memory, independent of $L$.
\end{cor}
\begin{proof}
Maintain the current products and multiply by the distance to each newly chosen node. In Gram--Schmidt order $j_1,\ldots,j_n$, write $V$ after permutation as $UR$ with $U$ isometric and $R$ upper triangular. The distance formula in Theorem~\ref{spectrum} shows that $|R_{ss}|\asymp_n\sqrt L g_s$. Every later entry in row $s$ is bounded by the distance of that column to the span of the first $s-1$ columns, hence by $O_n(\sqrt L g_s)$ by maximality. Therefore $R=\diag(\sqrt L g_s)B$ with both $B$ and $B^{-1}$ bounded in terms of $n$ alone by triangular inversion. The $g_s$ are nonincreasing. Singular value comparison gives the result.
\end{proof}
For example, with three nodes having scaled gaps of orders $\delta,\eta,\eta$, $0<\delta\ll\eta\ll1$, the singular values divided by $\sqrt L$ have orders $1,\eta,\delta\eta$. The final scale records both unresolved distances.

\section{Confluent inverse rows}
Batenkov and Diab \cite{BD} study the smallest singular value for clustered nodes with derivative data. The estimate below resolves individual derivative orders at each node and allows arbitrary multiplicities.
Let the distinct nodes now be $\xi_j$ with multiplicities $d_j$ of sum $n$. The columns of the confluent matrix are $\binom m\ell \xi_j^{m-\ell}$, $0\le\ell<d_j$, with row indices $0\le m<L$. For a fixed $j$ let $J$ consist of the nodes within $1/L$ of $\xi_j$, including $j$, and put
\[
 c=\sum_{i\in J}d_i,\qquad
 C(w)=\prod_{i\in J\setminus\{j\}}(w-\xi_i)^{d_i},\qquad
 b_s=[u^s]\,C(\xi_j+u)^{-1}.
\]
\begin{thm}
Writing $V$ for the confluent matrix and $k=d_j-\ell-1$, one has
\[
 \|(V^\dagger)_{(j,\ell),\cdot}\|_2
 \asymp_n L^{1/2-c}\max_{0\le s\le k} L^{k-s}|b_s|.
\]
\end{thm}
\begin{proof}
Write $Q(w)=(w-\xi_j)^{d_j}C(w)R(w)$ with $R$ formed from the far nodes. The column $(j,\ell)$ has resolvent $(w-\xi_j)^{-\ell-1}$, so the functional on $x$ with resolvent $A_0/Q$ takes the coefficient of $u^k$ in $(A_0/R)(\xi_j+u)/C(\xi_j+u)$. The columns are independent by uniqueness of partial fractions and the determination of the numerator by the first $n$ entries. On $|u|\le1/(2L)$, $|R(\xi_j+u)|\gg_n|R(\xi_j)|$. The disk estimate from Theorem~\ref{general} bounds $|A_0/R|$ there by $O_n(L^{1-c}\|x\|_2/\sqrt L)$. Cauchy's estimates give the stated upper bound. To attain each term up to constants take $A_0(w)=R(w)(w-\xi_j)^{k-s}$. The functional equals $b_s$, and expansion of the reciprocal of the surviving $c-k+s$ factors gives $\|x\|_2\ll_n L^{c-k+s-1/2}$.
\end{proof}

\section{Subsampling and sharpness}
For an integer $d\ge1$ and $0\le b<d$ put $y_m=h_{dm+b}$. Use
\[
 R(t)=\prod_{j=1}^n \sum_{v=0}^{d-1}(z_jt)^v,\qquad
 B_b(u)=\sum_{\ell\ge0}[t^{d\ell+b}]R(t)\,u^\ell .
\]
\begin{cor}\label{fold}
A two-sided estimate for every $M_q(y;I)$ is given by Theorem~\ref{general} with roots $z_j^d$ and numerator at the origin of the window
\[
 A_a(w)=w^{a+n-1}B_b(1/w)\pmod{\prod_j(w-z_j^d)},
\]
using the representative of degree less than $n$. Its constants are independent of $b,d$. The whole progression vanishes exactly when $B_b=0$.
\end{cor}
\begin{proof}
Multiply the original generating series by $\prod_j(1-z_j^d t^d)$ to get $R(t)$. Extraction of the residue class gives the rational function $B_b(u)/\prod_j(1-z_j^d u)$ with $\deg B_b<n$. Passage to $w=1/u$ and the remainder formula give the assertion.
\end{proof}
For example, $z=(1,-1)$ and $d=2$ give $B_1=0$ and $B_0=1-u$. The double root of the folded denominator predicts linear growth if one omits the numerator. The simple zero in $B_0$ removes exactly one power of $L$ in the disk formula.

\begin{cor}[Several places]
For distinct unramified prime ideals $\mathfrak p_i$, $1\le i\le r$, and proportional windows $I_i$ as in Theorem~\ref{main}, the $q$th power mean (with the $q$th root taken) of
$\big|\lambda_\pi(\prod_i\mathfrak p_i^{m_i})\big|$ over the box of exponents has order $\prod_i W_{L_i}(z(\mathfrak p_i))$ with constants depending only on $n,B,r,q$. A positive fraction of the box attains this order.
\end{cor}
\begin{proof}
Multiplicativity factors both the mean and the count obtained by imposing the individual lower bounds.
\end{proof}

The length threshold $n$ cannot be lowered in general. With the $n$th roots of unity the sequence is supported on multiples of $n$. Also the offset restriction in the upper bound is necessary for a formula involving $W_L$ alone, as the repeated root $1$ already shows. The full resolvent estimate has neither an offset restriction nor a root separation hypothesis.

\section{Proof of the multivariate comparison}

\begin{lem}\label{scalar}
In one coordinate, write $x_m=\sum_j a_j z_j^m$ and form the components $C$ at scale $1/L$ as in Theorem~\ref{multigram}. Then
\[
 L^{-1}\sum_{m=0}^{L-1}|x_m|^2
 \asymp_n\sum_C\sum_{k=0}^{n-1}
 \left|\sum_{j\in C}a_j\big(L(z_j-\zeta_C)\big)^k\right|^2 .
\]
\end{lem}
\begin{proof}
The resolvent of $x$ is $A_0/Q=\sum_j a_j/(w-z_j)$. Integrate this function times $(L(w-\zeta_C))^k$ around the union of disks of radius $1/(3L)$ about the nodes in $C$. No outside pole lies in that union, and the residues give the moment in the statement. On an arc from node $j$ the denominator has modulus $\gg_n D_j/L$, since all distances are at least $1/(3L)$ and at least $|z_i-z_j|-1/(3L)$. The numerator has modulus at most $D_j H_0$. The total length is $O_n(1/L)$ and the scaled power is bounded in terms of $n$. Theorem~\ref{general} now bounds all moments by the root mean square of $x$ up to a constant.

Conversely the moment sequence $b_k$ on a component of size $s$ satisfies a recurrence with characteristic polynomial $\prod_{j\in C}(X-L(z_j-\zeta_C))$. All its coefficients are bounded in terms of $n$, so $|b_k|\le C_n^{k+1}\max_{r<s}|b_r|$ by induction. The component contributes
$\sum_{k=0}^m\binom mk\zeta_C^{m-k}L^{-k}b_k$
to $x_m$. The bound $\binom mk L^{-k}\le1/k!$ for $m<L$ gives the other direction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{multigram}]
Apply Lemma~\ref{scalar} in each coordinate, summing the inequalities over the other coordinates and over the component and moment labels already introduced. The resulting form is comparable to
\[
 \sum_C\sum_{0\le\alpha_\ell<n}
       \left|\sum_{j\in C}a_j u_j^\alpha\right|^2 .
\]
All component partitions are formed on the original list, so zero coefficients at intermediate stages do not change the procedure.

On a cell of size $s$, terms with $|\alpha|\ge s$ can be dropped up to a constant. Indeed for $|t_\ell|\le1$ set $P_k(t)=\sum_{j\in C}a_j(\sum_\ell t_\ell u_{j\ell})^k$. The projected nodes have modulus at most $dn$, and their order-$s$ recurrence bounds $P_k$ through degree $d(n-1)$ by $O_{n,d}(\max_{r<s}|P_r|)$ pointwise. On the complex unit polydisk the latter maximum is bounded by the sum of the absolute moments of total degrees below $s$ times a constant. Cauchy's coefficient estimate bounds all the desired mixed moments, since each occurs multiplied by a positive multinomial coefficient. Finally the multinomial expansion of $K$ weights precisely the retained squared moments by positive integers bounded in terms of $n,d$. This proves the comparison.
\end{proof}

\section{Leverage on arbitrary rectangular grids}
For a subspace of sampled signals define the leverage of a row as the supremum of the fraction of total squared norm carried by that row. The leverages sum to the dimension, since they are diagonal entries of the orthogonal projection.

\begin{lem}\label{edge}
For any sum of at most $n$ unit-modulus powers on an interval of $L$ integers, the leverage of any one row is at most $C n^2/L$ with an absolute constant.
\end{lem}
\begin{proof}
Use $r\le n$ distinct nodes and let $G_k$ be the Gram matrix of the first $k$ rows. It suffices first to treat the initial row. Its leverage $h_k$ decreases in $k$. The last row has the same leverage by conjugating and reversing the sequence. The determinant lemma and invariance of the Gram determinant under translation thus give
$1-h_k=\det G_{k-1}/\det G_k$ for $k>r$.

Assume $L\ge4r$ and put $H=\lfloor L/2\rfloor$, $p=\lfloor H/r\rfloor$. We claim $G_L\le C^r G_H$. Split into progressions of step $p$. Each has its first $r$ entries in the first $H$ rows and length at most $6r$. Along it the generating function has denominator $\prod_{j=1}^r(1-z_j^p t)$ and numerator of degree below $r$. Its numerator coefficients are bounded by $2^r$ times the largest modulus of the first $r$ entries. The coefficients of the reciprocal denominator through degree $6r$ are at most $\binom{7r}{r}\le2^{7r}$. Expanding, squaring and summing on the disjoint progressions proves the claim. Therefore
\[
 (L-H)h_L\le\sum_{k=H+1}^{L}-\log(1-h_k)
 =\log\frac{\det G_L}{\det G_H}\le r^2\log C .
\]
Shorter lengths use $h_L\le1$. Any interior point is an endpoint of a subinterval of length at least $L/2$, proving the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rows}]
Write $h(m)$ for the leverage in the column space of $V$. Applying Lemma~\ref{edge} along successive coordinates gives
$h(m)\le C^d n^{2d}/N$. There is also the bound
\[
 h(m)\le \frac{n}{\prod_\ell b_\ell(m)}.
\]
Indeed in a box of side lengths $b_\ell(m)$, every row can be translated to $m$ while the whole box stays in $I$. Translation preserves the space up to rephasing the coefficients. The leverage of each of these rows in the smaller box is therefore at least $h(m)$, and the sum is at most $n$. For
$w_m=\prod_\ell\max\{b_\ell(m),L_\ell/n^{2d}\}^{-1}$,
these estimates imply $h(m)\ll_d n w_m$. When no coordinate is truncated use the second estimate, and when any coordinate is truncated use $w_m\ge n^{2d}/N$. By the harmonic sum $\sum_m w_m\ll_d\log^d(2n)$. Hence the class of functions
\[
 f(m)=|x_m|^2/p_m,\qquad x=Va,\quad\|x\|_2=1
\]
has mean one under $p$, values in $[0,K_0]$ and variance at most $K_0=C_d n\log^d(2n)$.

For $0<\eta\le1$ this class has a supremum norm $\eta$-net of representatives with logarithmic size $O_d(n\log(2N/\eta))$. To verify this, compare each value to a mesh of step $\eta$ from zero through $K_0+\eta$. The comparisons are signs of $O(NK_0/\eta)$ real polynomials of degree at most $2+2\sum_\ell L_\ell$ in $2n(d+1)$ real variables, namely the entries of the nodes and amplitudes. The amplitudes are already normalized by the constraint on $x$, so there is no denominator depending on the variables. Warren's strict sign bound \cite{War} gives at most $(C D m')^{v}$ patterns for $m'$ polynomials of degree $D$ in $v$ variables, using the trivial bound for $m'<v$. To allow ties, choose one point realizing each weak comparison pattern and shift all thresholds slightly down, preserving the finite list of strict gaps and making equality count as above. This gives the asserted net by choosing one representative per pattern.

Let $P_M-P$ be empirical minus true expectation. On the unit net Bernstein's inequality and a union bound give
\[
 \sup |(P_M-P)f|\ll_d
 \sqrt{K_0 A/M}+K_0 A/M,\qquad A=n\log(2N)+\log(2/\delta)
\]
except with probability $\delta/2$. For each $j\ge1$ consider pairs of representatives from the $2^{-j}$ and $2^{1-j}$ nets at distance at most $3\cdot2^{-j}$. Hoeffding's inequality and the two net sizes bound every centered empirical difference by
$O_d(2^{-j}\sqrt{(A+nj)/M})$
except with probability $\delta\,2^{-j-1}$. Successive approximants of each function form such pairs. Summing the convergent series proves the stated sampling estimate by homogeneity.

Finally the $N$ normalized grid characters are orthonormal and differences of any two are allowed signals. Their images lie in a ball of radius $\sqrt{3/2}$ with mutual distances at least one. Packing disjoint balls of radius $1/2$ in real dimension twice the complex output dimension proves the lower bound.
\end{proof}

\end{document}